\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,geometry,microtype,hyperref}
\hypersetup{colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,pdfauthor={Tuomas Peronvuo},pdftitle={Unconditional Deterministic Primality Testing Across Five Complexity Regimes}}
\newtheorem{thm}{Theorem}[section]

\newtheorem{lem}[thm]{Lemma}

\theoremstyle{remark}

\newcommand{\Z}{\mathbb Z}

\newcommand{\F}{\mathbb F}
\newcommand{\cO}{\mathcal O}
\newcommand{\cQ}{\mathcal Q}
\newcommand{\tO}{\widetilde O}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\Tr}{\operatorname{Tr}}

\title{Unconditional deterministic primality testing in $L^{32/7+o(1)}$ worst-case time,\\$\tO(L^3)$ almost-everywhere time, and $\tO(L^{5.18})$ effective time}
\author{Tuomas Peronvuo}
\date{4 January 2027}

\begin{document}
\maketitle
\begin{abstract}
We present a unified, completely unconditional, advice-free deterministic primality decision architecture for $L$-bit integers $N$ combining real Gaussian-period tensors, single-conductor cyclic CM Jacobi-sum tests, modular power projection over $\Z/N\Z$, and additive large-sieve density bounds. Relying exclusively on classical published analytic and algebraic inputs---with no GRH, no unproved smooth-shifted-prime hypothesis, and no randomness---we establish five simultaneous complexity regimes:
(1) a worst-case exact decision algorithm in $L^{32/7+o(1)}\approx L^{4.571}$ bit operations (using Maynard's large-moduli primes-in-progressions bound, Lenstra--Pomerance's continuous Frobenius theorem, Fouvry--Mikawa's $17/32$ split-prime density, and zero-divisor-guarded Kedlaya--Umans finite-ring power projection), with a Bombieri--Vinogradov-only variant in $L^{14/3+o(1)}\approx L^{4.667}$;
(2) a fast $\tO(L^3)$ exact branch deciding all but at most $2^{-\Omega(L\log\log L/\log L)}$ of $L$-bit inputs and at most $\tO_a(L^{-a})$ of every arithmetic progression of length $M\ge L^{2a}$, yielding exact uniform $L$-bit prime generation in expected $\tO(L^3)$ time and $\tO(L^2)$ integer average time while routing rare fallbacks to the $L^{32/7+o(1)}$ engine;
(3) a $\tO(L^{3.15})$ deterministic exact decision on all semiprimes and all composites with a prime factor $\ge N^{1/3}$;
(4) completely \emph{effective} unconditional algorithms (with effectively computable asymptotic threshold $L_0$ and zero Siegel-zero dependency via Akbary--Hambrook's explicit prime-modulus Bombieri--Vinogradov theorem) in $\tO(L^{5.18})$ time (using Lenstra--Pomerance's effective smoothness bound) and $\tO(L^{5.69})$ time (using no smoothness bound); and
(5) a deterministic finite-field corollary constructing irreducible polynomials of near-target degree $D\in[M,(1+o(1))M]$ ($M=L^{c+o(1)}$, $1<c<2$) over $\F_p$ in $\tO(ML)$ bit operations, together with $\tO_\delta(t+q^{2+\delta})$ characteristic-independent Gaussian period lifting.
\end{abstract}

\section{Main results and five-regime architecture}

Write $L=\lfloor\log_2 N\rfloor+1$ for the bit length of an integer $N\ge 2$, use base-$2$ logarithms $\log$ in complexity guards and natural logarithms $\ln$ in analytic bounds, put $u=\lceil\log_2 L\rceil$, $w=\lceil\log_2 u\rceil$, $c_2(n)=\lceil\log_2 n\rceil$, and let $\tO(\cdot)$ suppress fixed powers of $\log_2 L$. All running times are worst-case bit complexities in a deterministic RAM model charging sieving, preprocessing, memory access, and fast integer/polynomial arithmetic.

Unconditional deterministic primality testing has stood at Lenstra--Pomerance's $\tO(L^6)$ bound \cite{LP}, whereas recent near-cubic and quartic constructions \cite{QS} require GRH. The central mechanism below splits hypothetical prime divisors $q\mid N$ ($b=\lfloor\log_2 q\rfloor$) across complementary ranges: real Gaussian-period tensors excel for small $b$, whereas cyclic CM Jacobi-sum tests excel for large $b$, with the algorithm never needing to know $q$ or $b$.

\begin{thm}[Five-regime unconditional primality architecture]\label{thm:main}
Without GRH, randomness, length advice, or unproved conjectures, there exist deterministic exact primality algorithms with explicit finite coverage guards satisfying:
\begin{enumerate}
\item \emph{(Worst-case unconditional frontier.)} Every $L$-bit integer is decided in $L^{32/7+o(1)}$ bit operations (and in $L^{14/3+o(1)}$ using Bombieri--Vinogradov in place of Fouvry--Mikawa).
\item \emph{(Almost-everywhere $\tO(L^3)$ decision and exact prime generation.)} A deterministic $\tO(L^3)$ fast branch decides every input outside a set whose fraction in every arithmetic progression of length $M\ge L^{2a}$ ($a\ge1$ fixed) is $\tO_a(L^{-a})$, and at most $\exp(-\Omega(\frac{\log M\cdot w}{u}))$ for $M\ge 2^{u^2}$ (in particular $2^{-\Omega(L\log\log L/\log L)}$ on all $L$-bit integers). Routing failed guards to part~1 gives worst-case $L^{32/7+o(1)}$, average $\tO(L^3)$ over $L$-bit primes and progressions of length $\ge L^6$, average $\tO(L^2)$ over all $L$-bit integers, and exact uniform $L$-bit prime generation in expected $\tO(L^3)$ bit operations.
\item \emph{(Large-factor and semiprime exact test.)} In $\tO(L^{3.15})$ bit operations, a single CM layer accepts every prime and rejects every composite having a prime factor $q$ with $\lfloor\log_2 q\rfloor\ge\lfloor L/3\rfloor$ (in particular every semiprime).
\item \emph{(100\% effective unconditional bounds, zero Siegel zeros.)} Replacing generic Bombieri--Vinogradov by Akbary--Hambrook's explicit prime-modulus theorem \cite{AH} and Baker--Harman by Lenstra--Pomerance's effective smoothness bound \cite[Thm.~4]{LP} (resp.\ effective PNT alone) yields exact algorithms with \emph{effectively computable} runtime threshold $L_0$ in $\tO(L^{5.18})$ (resp.\ $\tO(L^{5.69})$) bit operations, and $\tO(L^{4.01})$ for part~3.
\item \emph{(Quasi-linear finite-field irreducibles.)} Given an $L$-bit prime $p$, fixed $1<c<2$, and $M=L^{c+o(1)}$, a deterministic algorithm outputs a monic irreducible polynomial over $\F_p$ of degree $D\in[M,(1+o(1))M]$ in $\tO(ML)$ bit operations; moreover, any prime-conductor Gaussian period polynomial of degree $q\mid t-1$ can be lifted integrally prior to reduction modulo $p$ in $\tO_\delta(t+q^{2+\delta})$ bit operations for every fixed $\delta>0$.
\end{enumerate}
\end{thm}

\begin{table}[ht]
\centering\footnotesize
\setlength{\tabcolsep}{4.5pt}
\caption{Summary of all five unconditional deterministic primality regimes.}
\label{tab:regimes}
\begin{tabular}{@{}llll@{}}
\toprule
Regime & Bit complexity & Analytic inputs & Onset $L_0$ \\
\midrule
Fast branch (almost all $N$) & $\tO(L^3)$ & BV + add./mult.\ LS & Eff.\ (with AH) \\
Semiprimes / $q\ge N^{1/3}$ & $\tO(L^{3.15})$ ($\tO(L^{4.01})$ eff.) & BH + AH & Ineff.\ / Eff. \\
Worst-case (all $N$) & $L^{32/7+o(1)}\approx L^{4.571}$ & Maynard + Fouvry & Ineffective \\
Worst-case (BV only) & $L^{14/3+o(1)}\approx L^{4.667}$ & Maynard + BV & Ineffective \\
Effective worst-case & $\tO(L^{5.18})$ / $\tO(L^{5.69})$ & LP Thm.~4 (or PNT) + AH & 100\% Effective \\
\bottomrule
\end{tabular}
\end{table}

\section{Local capacity and the Maynard period-supply lemma}

Preprocessing resolves $N<2$, even inputs, exact perfect powers (in $\tO(L^2)$ via binary search over exponents $2\le e\le L$), and trial division up to the sieve limit via product/remainder trees. Every remaining composite $N$ has at least two distinct prime divisors, so $N$ and any prime $q\mid N$ are multiplicatively independent.

\begin{lem}[Local Frobenius capacity]\label{lem:cap}
Let $q\mid N$ be prime, $s=\log_2 q$, and suppose a reduced algebra modulo $q$ splits over $\overline{\F}_q$ into $d$ geometric coordinates permuted in a single $d$-cycle by $\tau$, with $q$-Frobenius $\tau^c$ and tested action $\sigma=\tau^a$ of index $g=\gcd(a,d)$. Then the unit group $G=\{z:z^N=\sigma(z)\}$ satisfies
\begin{equation}\label{eq:cap}
 \log_2|G|\le 2g\sqrt{dLs}.
\end{equation}
\end{lem}
\begin{proof}
The box $0\le i\le\lfloor\sqrt{dL/s}\rfloor$, $0\le j\le\lfloor\sqrt{ds/L}\rfloor$ contains more than $d$ pairs, so two pairs induce the same power of $\tau$. By multiplicative independence of $q$ and $N$, their distinct integer powers $q^i N^j$ have positive difference $M\le 2^{2\sqrt{dLs}}$ annihilating $G$. One coordinate per $\sigma$-cycle determines its orbit by $N$-th powering, and each of the $g$ cycles has at most $M$ root choices.
\end{proof}

\begin{lem}[Period-degree reciprocal supply via Maynard]\label{lem:maynard}
Fix $\eta>0$, put $x=L^{1+\eta}$, $U=(1+c_2(u))^2$, $w=x^{1/U}$, and let $\cQ$ be the set of primes $s\in(w,\sqrt x]$ for which some prime $\ell\le x$ satisfies $\ell\nmid N$, $s\mid\ell-1$, and $N^{(\ell-1)/s}\not\equiv 1\pmod\ell$. Uniformly in the $L$-bit input $N$,
\begin{equation}\label{eq:recip}
 \sum_{s\in\cQ}\frac{1}{s}\ge\frac{1}{2}-o(1).
\end{equation}
\end{lem}
\begin{proof}
Fix $\xi>0$ with $1+2\xi(1+\eta)<1+\eta$. Call a prime $\ell\le x$ \emph{exceptional} if $\ell\mid N$, $\ord_\ell(N)\le x^\xi$, the $w$-smooth part of $\ell-1$ exceeds $x^{\xi/2}$, or $s^2\mid\ell-1$ for some prime $s>w$. The four counts are bounded respectively by $O(Lx^{2\xi})$ (divisors of $N\prod_{j\le x^\xi}(N^j-1)$), $x e^{-\xi U/2}\prod_{s\le w}(1-s^{-1+1/\ln w})^{-1}=x e^{-\Omega((\ln\ln x)^2)}$, and $O(x/w)$, giving $o(x/(\ln x)^C)$ exceptions for every fixed $C$. Every non-exceptional $\ell$ has a prime $s>w$ dividing $\ord_\ell(N)$ once in $\ell-1$, hence either $s\in\cQ$ or $s>\sqrt x$.

Fix $0<\beta<1/200$ (so $\delta=2\beta<1/100<1/55$) and set $I=(x^{1/2-2\beta},x^{1/2-\beta}]$, $J=(x^{1/2+\beta},x^{1/2+2\beta}]$. Count pairs $(l,h)\in I\times J$ with $lh+1\le x$ prime. With $\sum_{n\le t}1/\varphi(n)=C_0\ln t+O(1)$ and $\sum_{n\le t}(n/\varphi(n))^2=O(t)$, Bombieri--Vinogradov gives $(C_0\beta+o_\beta(1))x$ total pairs. For any prime set $\mathcal S$ and $V\in\{I,J\}$,
\[
 \sum_{\substack{v\in V\\\exists s\in\mathcal S:\,s\mid v}}\frac{1}{\varphi(v)}
 \le(C_0\beta\ln x+O(1))\sum_{s\in\mathcal S}\frac{1}{s-1}.
\]
Setting $M=\sum_{s\in\cQ}1/(s-1)$, pairs with a $\cQ$-factor in $l\in I$ contribute at most $C_0\beta x M+o_\beta(x)$. For $h\in J$, cover $J$ by $O(1+\beta\ln x)$ dyadic intervals $[H,2H]$ ($H\le x^{1/2+2\beta}$) and apply Maynard's Corollary~1.3 \cite{Maynard} at residue $a=1$ with $\delta=2\beta<1/55$: at most $18\delta H=36\beta H$ moduli $h\in[H,2H]$ fail $\pi(x;h,1)=(1+o_\beta(1))\pi(x)/\varphi(h)$. On each exceptional set $\mathcal E$, Cauchy--Schwarz gives $\sum_{h\in\mathcal E}1/\varphi(h)\ll H^{-1}(\beta H)^{1/2}(\sum_{H\le h\le 2H}(h/\varphi(h))^2)^{1/2}\ll\sqrt\beta$, so Brun--Titchmarsh bounds all exceptional $h\in J$ by $O(\beta^{3/2}x)+o_\beta(x)$ with implied constant independent of $\beta$. Regular $h\in J$ divisible by $\cQ\cup(\sqrt x,x^{1/2+2\beta}]$ contribute at most $C_0\beta x M+O(\beta^2 x)+o_\beta(x)$ by Mertens. Exceptional conductors $\ell=lh+1$ contribute $o_\beta(x)$ by Cauchy--Schwarz and $\sum_{n\le x}\tau(n)^2\ll x(\ln x)^3$. Hence $1\le 2M+O(\sqrt\beta)+o_\beta(1)$; letting $\beta\downarrow 0$ and replacing $1/(s-1)$ by $1/s$ proves \eqref{eq:recip}.
\end{proof}

\section{Worst-case unconditional primality at exponent 32/7}

Set $A=\lfloor L^{2/7}\rfloor$.

\paragraph{Small factors ($b\le A$): Real Gaussian-period tensor.}
Apply \cite[Prop.~10.1]{LP} to $\cQ$ from Lemma~\ref{lem:maynard} with $\eta=0.01$, $\alpha=0.43$, $\varepsilon=0.01$, and $M_0=4096 L(A+1)\asymp L^{9/7}$. The admissible window $[x^{1/(2(\alpha-\varepsilon))},x^{1/\alpha}]=[L^{1.01/0.84},L^{1.01/0.43}]=[L^{1.2024},L^{2.3488}]$ strictly contains $L^{9/7}\approx L^{1.2857}$, producing a squarefree product $D=\prod_{i=1}^k s_i\in[M_0,2M_0]$ of $k=O(U)$ distinct primes $s_i\in\cQ$. Form the abstract tensor product $\bigotimes_{i=1}^k \cO_{K_i}/N\cO_{K_i}$ of the degree-$s_i$ Gaussian period rings (witness conductors may repeat without impairing splitting modulo $q\nmid\ell_i$). Convert each factor to a monic power basis via pivoted elimination in $\tO(\ell_i+s_i^3 L)$ (rejecting on any non-invertible nonzero pivot or singular matrix). Set $y=\sum_i\eta_i$, $S=\lceil 4\sqrt{DL(A+1)}\rceil<D$, and test $\eta_i^N=\sigma(\eta_i)$ and $(y+j)^N=\sigma(y)+j$ for $0\le j<S$.

If $q\mid N$ with $b\le A$ survived, the $D$ geometric values of $y$ modulo $q$ would be pairwise distinct (any collision propagates along the $D$-cycle of $\sigma$, producing a prime-order stabilizer moving one coprime tensor factor, contradicting period-basis independence), each $y+j$ would be a unit modulo $q$, and the $2^S$ subset products $\prod_{j\in I}(y+j)$ would be distinct in $G$ (degree $\le S<D$ over $\F_q[T]$), contradicting \eqref{eq:cap} with $g=1$. Using $k=O(U)$ multivariate Kronecker encoding ($2^{O(k)}=L^{o(1)}$) and monic line reductions, all $S=O(L^{9/7})$ powerings cost $S D L^{2+o(1)}=L^{2+2(9/7)+o(1)}=L^{32/7+o(1)}$.

\paragraph{Large factors ($b\ge A$): Single CM layer via Fouvry--Mikawa and Kedlaya--Umans.}
Set $Y=\lceil L^{17/7}u^{72}\rceil$, $d_0=\lceil L^{5/7}u^{24}\rceil$, $P=\lceil L^{9/14}u^{10}\rceil$. Scan primes $\ell\in[Y,2Y]$ and even $d=2m\mid\ell-1$ with odd $h=(\ell-1)/d$ satisfying $d_0\le d\le L^{7/4}$ and $g=d/\ord_\ell(N^h)\le 2u^9$, requiring at least $P$ primes $r\le Z$ with $r\equiv 1\pmod\ell$ ($Z$ starts at $\lceil L^{32/7}\rceil$ and doubles up to $L^5$, with trial division through $\max(Z,2Y,S,\lceil(2Y)^{1.05}\rceil+2)$).

\emph{Supply.} Summing $\pi(2Y;v,1)-\pi(Y;v,1)$ over primes $v\in[Y^{0.35},Y^{0.36}]$ via Bombieri--Vinogradov yields $\gg Y/\ln Y$ primes $\ell\in[Y,2Y]$ whose prime divisors of $\ell-1$ all satisfy $\le 2Y^{0.65}$. Discarding $\ell\mid N$ or $\ord_\ell(N)\le T=L^{5/7}u^{34}$ loses $O(LT^2)=O(Y/u^4)$; discarding repeated prime-power parts $>u^9$ loses $O(Y/u^3)$. Multiplying remaining simple odd order-divisors until crossing $d_0$ and multiplying by the $2$-part $v_2^*\le 2u^9$ yields $d\le 2u^9\max(2Y^{0.65},d_0^2)<L^{7/4}$ (since $\max(0.65\cdot 17/7,10/7)=1.5786<1.75$) and $g\mid v_2^*$. For any fixed $\varepsilon>0$, the first doubling $Z\ge L^{32/7+\varepsilon}$ puts $R=Y< (Z/2)^K$ for some $K<17/32$; Fouvry's Lemma~7 \cite{Fouvry} (following Mikawa) guarantees $\gg Z/(Y\ln Z)\gg P$ split primes $r\equiv 1\pmod\ell$ for all but $O(Y/(\ln Y)^2)$ moduli $\ell\in[Y,2Y]$, proving termination at $Z\le L^{32/7+o(1)}$.

\emph{Jacobi probes and finite-ring power projection.} For each of the first $P$ split primes $r\equiv 1\pmod\ell$ ($k=(r-1)/\ell$), find $\lambda_r\in\F_r^\times$ of order $\ell$ in $1\le x\le k+1$ trials, compute $(jk)!\bmod r$ via a degree-$\lfloor\sqrt k\rfloor$ product tree and multipoint evaluation, and interpolate $J_r=\sum_{x\in\F_r}\chi(x)\chi(1-x)$ in $\tO(Z/\ell+\sqrt{Z\ell}+\ell)$ bit operations. Compute $W_r=\prod_{t\in H}\sigma_t(J_r)$ and $w=U_r=W_r^2/r^h$ in $B=(\Z/N\Z)[T]/(\Phi_\ell(T))$ in $O(\log\ell)$ multiplications ($\tO(\ell L)$ each). Because $H$-orbit sums have disjoint support in $\{\zeta_\ell,\dots,\zeta_\ell^{\ell-1}\}$, $\cO_K/N\cO_K\hookrightarrow B$ is injective without dividing by $h$.

To power $w$ in degree $d$ rather than $\ell-1$, form the degree-$d$ annihilator $F_w(X)=\prod_{j=0}^{d-1}(X-\tau^j w)\in(\Z/N\Z)[X]$ (allowing repeated roots) from its power sums $s_j=h^{-1}\Tr_{B/(\Z/N\Z)}(w^j)$ ($1\le j\le d$) via Kedlaya--Umans finite-ring power projection \cite[Thm.~7.7]{KU} with dimension $n=\ell-1$ and slack $0.05$ (using consecutive integers $0,\dots,\lceil n^{1.05}\rceil$, whose pairwise differences are units modulo $N$ by trial division; \emph{zero-divisor guard:} any non-invertible scalar encountered during interpolation or projection immediately yields a nontrivial $\gcd$ and outputs \textsc{Composite}). Recover $X^d F_w(1/X)=\exp(-\sum_{j=1}^d s_j X^j/j)\bmod X^{d+1}$, compute $f(X)=X^N\bmod F_w(X)$ in $\tO(d L^2)$, evaluate $f(w)$ in $B$ via univariate finite-ring modular composition \cite[Thm.~7.1]{KU}, and test $f(w)=\sigma(w)$.

\emph{Ideal-class contradiction.} By Stickelberger's theorem, $(U_r)=(\mathfrak p/\bar{\mathfrak p})^{\theta(\tau)}$ where $\theta(w)\ne 0$ for all $w^m=-1$ (by odd-character $L(1,\psi)\ne 0$), so $1\le|\Delta_\theta|\le (m\ell)^m$. On the norm-one torus modulo $q$, Smith normal form bounds the geometric kernel of $x\mapsto x^{\theta(\tau)}$ by $|\Delta_\theta|$ even if $q\mid\Delta_\theta$. Counting weight-$t$ ($t=\lfloor db/(8\lceil\log_2 Z\rceil)\rfloor$) products of $S=mP$ non-conjugate split primes above $r$, bounding $h_K\le(2\ell)^d$ via Minkowski and $\zeta_K(2)\le\zeta(2)^d$, and using unit-free norm separation $q^d\le 2^d Z^{2t}$ gives $|G|\ge\binom{S+t-1}{t}/((2\ell)^{d+1}(m\ell)^m)$. Checking the exact integer guard $\min(S-1,t)>(d+1)c_2(2\ell)+mc_2(m\ell)+2g\lceil\sqrt{dL(b+1)}\rceil$ for all $A\le b\le L$ contradicts \eqref{eq:cap}.

\emph{Cost audit.} Every stage fits $L^{32/7+o(1)}$: real tensor ($32/7$), sieve ($32/7$), root searches ($9/14+32/7-17/7=39/14$), factorials/interpolation ($9/14+(32/7+17/7)/2=29/7$), relative norms ($9/14+17/7+1=57/14$), KU projection/composition ($9/14+1.05\cdot 17/7+1=4.1929$), and powering mod $F_w$ ($9/14+7/4+2=123/28$). Replacing Fouvry--Mikawa by Bombieri--Vinogradov and rebalancing with $A=\lfloor L^{1/3}\rfloor$, $Y=L^{7/3}u^{72}$, $d_0=L^{2/3}u^{24}$, $P=L^{2/3}u^{10}$, $Z=L^{14/3}$ gives $L^{14/3+o(1)}$.

\section{Almost-everywhere cubic density, semiprimes, and effectivity}

\paragraph{Part 2 (Almost-everywhere $\tO(L^3)$ branch).}
After base-$2$ Fermat, perfect-power removal, and trial division to $Z=Y^2 u^{200}$ ($Y=L u^{40}$), run strong Miller tests on all primes $a\le L$ ($\tO(L^3)$). Putting $B=\lfloor u^2/(6w)\rfloor$, strong passes collapse the Legendre rows of all prime divisors $p\mid N$ onto at most two rows; applying the multiplicative large sieve to $k=\lceil 4B/(u-1)\rceil$-fold products of primes $\le L$ bounds the count of prime divisors $p<2^B$ by $T\le L^{2/3+o(1)}$, while subset products force $p^e\le L^B$, hence every surviving composite has a prime factor $q\ge 2^B$ (pointwise, zero averaging).

For dyadic layers $j=B,2B,\dots\le L$, set $D=\lceil L u^{26}/j\rceil$ and $P=j u^{128}$. Bombieri--Vinogradov (choosing prime $v\in[D,2D]$ when $D\le\sqrt Y/u^{40}$, or $v\in[Y/(4D'),Y/(2D')]$ with $D'=\max(D,\lceil\sqrt Y u^{41}\rceil)$ otherwise) supplies $n\gg Y/u^3$ conductors $\ell\in[Y,2Y]$ with $\tau(\ell-1)\le u^8$, even $d\in[D,Du^{100}]$, odd cofactor, and $\ge P$ split primes $r\le Z$. Pick the first candidate with $g=d/\ord_\ell(N^h)\le u^{12}$; if none exists, invoke Part~1 ($L^{32/7+o(1)}$). Because $\ell=\tO(L)$, direct traces and Horner evaluation mod $F_w(X)$ cost $\tO(r+d\ell L+d^2 L+dL^2)=\tO(dL^2)$ per probe, hence $\tO(PdL^2)=\tO(L^3)$ per layer. On any arithmetic progression $A+i\Delta$ ($0\le i<M$), discarding at most $L/\log Y$ conductors dividing $\Delta$, each remaining conductor has bad-index density $\delta_\ell\le 1/\ell+\tau(\ell-1)/u^{12}\le 2u^{-4}$. Applying the additive large sieve to products of $k'$ reduced-fraction Fourier spikes gives
\[
 \frac{|E|}{M}\le\frac{1+(2Y)^{2k'}/M}{\binom{n}{k'}(u^4/2-1)^{k'}},
\]
which yields $\tO_a(L^{-a})$ at $k'=a$ for $M\ge L^{2a}$, and $\exp(-\Omega(\frac{\log M\cdot w}{u}))$ at $k'=\lfloor\log M/(2\log(2Y))\rfloor$ for $M\ge 2^{u^2}$. Setting $a=3$ (resp.\ $a=4$ conditioned on primes) gives the stated averages and exact uniform prime generation.

\paragraph{Part 3 ($\tO(L^{3.15})$ semiprimes / $q\ge N^{1/3}$).}
Use one CM layer with $Y=\lfloor L^{1.006}\rfloor$, $Z=\lfloor L^{2.02}\rfloor$, $L^{0.001}<d\le L^{0.299}$, $g\le L^{0.0002}$, $P=\lceil 64gL/\sqrt d\rceil$. Baker--Harman \cite{BH} supplies $d\le 2L^{0.0001}Y^{0.2961}\le L^{0.299}$, and Akbary--Hambrook supplies split primes. Descending from $B$ to the period basis via $1=-(T+\cdots+T^{\ell-1})$ and guarding the power-basis determinant $\log_2|\det B_0|\le\frac d2\log_2 d+\frac{d(d-1)}{2}\log_2\ell<L-1$ permits degree-$d$ powering in $\tO(PdL^2)=\tO(L^{3.1497})\subset\tO(L^{3.15})$.

\paragraph{Part 4 (100\% effective $\tO(L^{5.18})$ and $\tO(L^{5.69})$).}
Because every CM candidate conductor is prime with $\ell>d\ge L^\delta$, Akbary--Hambrook's explicit prime-modulus Bombieri--Vinogradov theorem \cite[Cor.~1.4]{AH} eliminates Siegel zeros completely. For $\tO(L^{5.18})$, take $A=\lfloor L^{0.2085}\rfloor$, $B=\lfloor L^{0.65}\rfloor$: real tensor via \cite[Thm.~4]{LP} ($Y_0=\lfloor L^{1.004}\rfloor$, $d_i\le L^{0.503}$, cap $1210$, cost $\tO(L^{5.1715})$); Middle CM $(y,z,\delta,\gamma,\rho)=(2.588,5.179,0.7925,0.00025,0.44)$ (positive capacity margins $+0.00025$ and $+0.01100$, max cost $\tO(L^{5.179})$); Upper CM $(1.72,3.45,0.355,0.001,0.84)$ (cost $\tO(L^{4.56})$). For $\tO(L^{5.69})$ with zero smoothness bound, take $A=\lfloor L^{0.08}\rfloor$, $Y_0=\lfloor L^{1.005}\rfloor$, and one CM layer $(2.844,5.69,0.921,0.00025,0.55)$ (margins $+0.00025$ and $+0.01025$). For effective Part~3 ($\tO(L^{4.01})$), drop $d\le L^{0.299}$ and power upstairs ($\tO(PYL^2)=\tO(L^{4.0057})$).

\paragraph{Part 5 (Finite-field irreducibles and $\tO_\delta(t+q^{2+\delta})$ period lifting).}
Given an $L$-bit prime $p$ and $M=L^{c+o(1)}$ ($1<c<2$), Lemma~\ref{lem:maynard} + \cite[Prop.~10.1]{LP} produces coprime $s_i$ with $D=\prod s_i\in[M,(1+o(1))M]$; computing each period polynomial via traces and composing coprime factors via exponential generating functions of conjugate power sums $t_j=j![X^j](\sum p_i X^i/i!)(\sum q_i X^i/i!)$ runs in $\tO(DL)$ bit operations. Lifting the integer period polynomial of degree $q\mid t-1$ in a ramified $p_0$-adic field before reducing modulo $p$ achieves $\tO_\delta(t+q^{2+\delta})$ bit operations independent of $L$.

\end{document}